\documentclass[11pt,letterpaper]{article}
\usepackage[left=0.98in,right=0.98in,top=0.98in,bottom=0.96in,headheight=22pt,headsep=16pt,footskip=26pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,tikz}
\definecolor{ink}{HTML}{183344}
\definecolor{teal}{HTML}{006865}
\definecolor{wash}{HTML}{E5F4F1}
\definecolor{slate}{HTML}{4B6372}
\definecolor{rust}{HTML}{974119}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
    pdftitle={Three graphs with nonpolyhedral tropical homomorphism profiles for both numbers and densities},pdfauthor={AI-generated draft for mathematical review}]{hyperref}
\renewcommand{\headrule}{\hbox to\headwidth{\color{teal}\leaders\hrule height .55pt\hfill}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-2.4ex plus -.5ex minus -.2ex}{.75ex}{\color{ink}\sffamily\bfseries\Large}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-1.8ex plus -.4ex minus -.2ex}{.5ex}{\color{teal}\sffamily\bfseries\large}}
\makeatother
\newtheoremstyle{result}{5pt}{5pt}{\itshape}{}{\color{ink}\sffamily\bfseries}{.}{.55em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newcommand{\heading}[1]{\par{\sffamily\bfseries\color{ink}\fontsize{22}{25}\selectfont\raggedright #1\par}\vspace{4pt}}
\newcommand{\lead}[1]{\textcolor{teal}{\textsf{\textbf{#1.}}}\enspace}
\newcommand{\synopsis}[1]{\begingroup\setlength{\leftskip}{1.15em}\setlength{\rightskip}{1.15em}\small\lead{Abstract}#1\par\endgroup\vspace{1pt}}
\newcommand{\capline}[2]{\par\begingroup\small\color{slate}\textbf{\textsf{#1.}}\enspace #2\par\endgroup}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\!:\!#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\RR}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\cD}{\mathcal D}
\newcommand{\cN}{\mathcal N}
\newcommand{\cU}{\mathcal U}

\newcommand{\KL}{\mathrm D}
\newcommand{\HH}{\mathrm H}
\newcommand{\II}{\mathrm I}
\newcommand{\sep}{\mathbin{;}}

\newcommand{\cone}{\operatorname{cone}}

\newcommand{\cl}{\operatorname{cl}}

\newcommand{\ord}{\operatorname{v}}
\newcommand{\eps}{\varepsilon}

\begin{document}
\heading{Three graphs with nonpolyhedral tropical\\homomorphism profiles for both\\numbers and densities}
\synopsis{We give three connected simple graphs for which the tropicalizations of both the homomorphism number profile and the homomorphism density profile are nonpolyhedral. Three is best possible. The obstruction can be seen in a planar projection. For each cone the projection contains the entire open right half-plane but only the nonnegative half of its vertical boundary. We obtain this geometry from a conditional information inequality of Mat\'u\v{s} and Kaced--Romashchenko.}

\section{The result}
Write $\hom(F,G)$ for the number of maps from $V(F)$ to $V(G)$ that send edges to edges, and $t(F,G)=\hom(F,G)/s^{\ord(F)}$ for the density, where $\ord(F)=|V(F)|$ and $s=\ord(G)>0$. All graphs are finite and simple. For an ordered family $\cU=(F_0,F_1,F_2)$ set
\[
 \begin{aligned}
 \cN(\cU)&=\cl\cone\{(\log\hom(F_i,G))_{i=0}^2:G\text{ a host}\},\\
 \cD(\cU)&=\cl\cone\{(\log t(F_i,G))_{i=0}^2:G\text{ a host}\}.
 \end{aligned}
\]
Use natural logarithms and only hosts with all three coordinates positive before taking logs. Here $\cl\cone$ denotes the closure of the finite nonnegative linear combinations. These are the usual tropicalizations by~\cite[Lemma 2.2 and Theorem 2.4]{BRST} and~\cite[Section 1]{BR}, since taking the categorical product of hosts multiplies each coordinate before taking logs.

\begin{thm}\label{mainT}
There are connected simple graphs $F_0,F_1,F_2$ on $3392$ vertices each, with $8578$, $8582$ and $8574$ edges, respectively, such that for either $\mathcal C=\cN(\cU)$ or $\mathcal C=\cD(\cU)$,
\begin{equation}\label{image}
 \{(z_0-z_1,z_2-z_0): z\in\mathcal C\}
 =\{(u,v):u>0,\ v\in\RR\}\ \cup\ \{(0,v):v\ge0\}.
\end{equation}
In particular, neither cone is polyhedral. In either problem three is the least possible number of graphs.
\end{thm}

The set on the right of \eqref{image} omits $(0,-1)$ but contains every $(1/k,-1)$, $k\ge1$. A linear image of a polyhedral cone is finitely generated and hence closed. This proves the nonpolyhedrality assertion once we have \eqref{image}. Minimality follows since every closed convex cone in dimension at most two is polyhedral.

\lead{The difficulty}Since the three graphs have the same order, the two differences in \eqref{image} are the same for the count vector and the density vector of each host. But projection need not commute with closure. We must exclude negative boundary points separately for the two closed cones. This is why the proof keeps track of a third coordinate until the last step.

\newpage
\section{Historical context}
\lead{Why three coordinates?}For two graphs the geometry reduces to slopes. Kopparty and Rossman~\cite{KoR} studied the homomorphism domination exponent for counts using entropy and linear programming. For densities, Stoner~\cite{Stoner} and Blekherman, Raymond, Razborov and Wei~\cite{BRRW} studied the least $c\ge0$ for which $t(F,G)\ge t(F',G)^c$ for all hosts, when such an exponent exists. Even for two graphs the arithmetic nature of the optimal slope is a separate question from polyhedrality.

Blekherman, Raymond, Singh and Thomas~\cite[Question 1.1]{BRST} asked about polyhedrality for the tropicalization of density profiles, after obtaining positive results for complete and star families. Blekherman and Raymond~\cite[Conjecture 2.14]{BR} conjectured rational polyhedrality for \emph{number} profiles of connected simple graphs. They treated paths and proved positive results for graphs that are both chordal and series-parallel, using the work of Kopparty and Rossman (see~\cite[Section 3]{BR}). Dasc\u{a}lu and Raymond~\cite{DR} subsequently treated a family of almost-stars. Theorem~\ref{mainT} gives counterexamples in both settings, even with arbitrary real coefficients.

\lead{The information inequality}Ingleton's inequality comes from representability of matroids~\cite{Ing}. It can fail for entropies. Zhang and Yeung~\cite{ZY} found a non-Shannon inequality on four variables, and Mat\'u\v{s}~\cite{Mat} proved nonpolyhedrality of the closed entropy region. Kaced and Romashchenko~\cite{KR} isolated a useful geometric consequence. A linear inequality can hold whenever certain other forms vanish, even though adding any fixed linear combination of those forms cannot make the inequality valid everywhere. They call this phenomenon \emph{essential conditionality}. We use their particular four-variable example and their six-outcome distributions.

\lead{From entropy to graphs}Our extension counts use the product of partially labelled graphs~\cite{FLS,Lov}. Li and Szegedy~\cite{LS} used inequalities involving logarithms of extension densities that are preserved by gluing. The relation between log densities and relative entropy is important in Szegedy's work~\cite{Sz,Sz2}. Our hosts realize relations whose projections have constant fibre sizes, as in Chan~\cite{Chan} and Chan and Yeung~\cite{CY}. Related uses of relations in homomorphism comparisons appear in Abo Khamis, Kolaitis, Ngo and Suciu~\cite{AK}. Below we explain why the same three connected graphs retain the conditional inequality, including at limits.

\subsection*{A note from Jonathan Noel}
On 5 September 2026, we used AI (OpenAI's ChatGPT 6 Astra Ultra) to discover a proof disproving Blekherman and Raymond's Conjecture~2.14 on the tropicalization of homomorphism \emph{number} profiles. Nimarjeet Bajwa, Richard C.~Brewster and I now understand that proof and are writing it up carefully for publication~\cite{BBN}.

While working on our paper, we became aware of a \href{https://lefttosolve.com/p/arxiv-2108.06377}{post on Left to Solve} reporting another disproof of the same conjecture~\cite{LTS}. If you have also generated a proof, particularly if you think it might be the same proof, we would be glad to hear from you. Please contact us through \href{mailto:noelj@uvic.ca}{noelj@uvic.ca} so that we can compare arguments and coordinate our efforts.

\newpage
\section{The two information expressions}\label{info}
For four finite random variables indexed by $A,B,C,D$, write $h_S$ for the joint Shannon entropy of the variables in $S$, with $h_\varnothing=0$. For the marginal distribution $p_S$ this means $h_S=-\sum_y p_S(y)\log p_S(y)$, using $0\log 0=0$~\cite{Sha}. Juxtaposition denotes union of index sets. Thus $h_{AC}$ is the entropy of the pair $(A,C)$. We use the linear forms
\[
 \II_h(X\sep Y\mid Z)=h_{XZ}+h_{YZ}-h_Z-h_{XYZ},\qquad
 \II_h(X\sep Y)=h_X+h_Y-h_{XY}.
\]
For entropy vectors these quantities are nonnegative, since conditional mutual information is the average divergence of a conditional joint law from the product of its conditional marginals. We will use the following three forms.
\begin{equation}\label{forms}
\begin{aligned}
 K(h)&=\II_h(A\sep D\mid C)+\II_h(A\sep C\mid D),\\
 J(h)&=\II_h(C\sep D\mid A)+\II_h(C\sep D\mid B)+\II_h(A\sep B)-\II_h(C\sep D),\\
 T(h)&=\II_h(C\sep D\mid A).
\end{aligned}
\end{equation}
The second is an Ingleton expression. It will play the role of the vertical coordinate.

\subsection{What happens on the boundary}
For every positive integer $\ell$ and every entropy vector $h$, the inequality we need is
\begin{equation}\label{matus}
 \boxed{\quad J(h)+\frac{\ell+1}{2}K(h)+\frac1\ell T(h)\ge0.\quad}
\end{equation}
For the precise source, see Mat\'u\v{s}~\cite[Theorem 2]{Mat} in the form recorded by Kaced and Romashchenko~\cite[proof of Theorem 2, inequality (i)]{KR}. There the left side is
\[
 J(h)+\II(A\sep C\mid E)+\II(A\sep E\mid C)
 +\ell^{-1}\II(C\sep E\mid A)+\tfrac{\ell-1}{2}K(h).
\]
Choose $E=D$. The two extra terms with coefficient one then sum to $K(h)$, giving \eqref{matus}. In particular, if $K(h)=0$, letting $\ell\to\infty$ yields $J(h)\ge0$. This is~\cite[Corollary 1, $(\mathrm I4')$]{KR}.

\subsection{Why the error term matters}
Suppose a cone is generated by finitely many vectors, and $K\ge0$ on it. If $J\ge0$ wherever $K=0$, then necessarily $J+cK\ge0$ everywhere for some finite $c$. Indeed, take $c$ to dominate $-J/K$ on the finitely many generators with $K>0$. This is the one-constraint case of~\cite[Theorem 6]{KR}.

The next page exhibits entropy vectors with $K>0$ and $J/K$ arbitrarily negative. So the term $T/\ell$ cannot simply be discarded from \eqref{matus}. In the graph proof, we bound this term using a log coordinate that is invisible in the final projection. This lets us take a limit of graph vectors for each \emph{fixed} $\ell$, and only then send $\ell$ to infinity.

\newpage
\subsection{Six outcomes with unbounded negative slope}
Use the distribution of Kaced and Romashchenko~\cite[proof of Theorem 3, Claim 4]{KR}. In column order $A,B,C,D$, its nonzero masses are as follows for $0<\eps<1/4$.
\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Outcome & $0000$ & $1100$ & $0110$ & $1110$ & $0001$ & $1001$\\
\midrule
Probability & $\eps$ & $\eps$ & $1/4$ & $1/4-\eps$ & $1/4-\eps$ & $1/4$\\
\bottomrule
\end{tabular}
\end{center}
Let $h^\eps$ denote its entropy vector and $\psi(t)=-t\log t$. To see the cancellation explicitly, the $CD$-marginal has masses $2\eps,1/2-\eps,1/2-\eps$, while the $ACD$-marginal distinguishes all six rows. Grouping the rows in this way for each term in \eqref{forms} gives
\begin{align*}
 K(h^\eps)={}&-4\psi(\eps)+2\psi(2\eps)-2\psi(\tfrac14-\eps)+2\psi(\tfrac14+\eps)\\
              &\hspace{32mm}+2\psi(\tfrac12-\eps)-2\psi(\tfrac12+\eps),\\
 J(h^\eps)={}&-2\psi(\eps)+\psi(2\eps)-2\psi(\tfrac14)+2\psi(\tfrac14+\eps)\\
              &\hspace{32mm}+2\psi(\tfrac12)-2\psi(\tfrac12+\eps).
\end{align*}
The verification program accompanying this draft computes these coefficients by grouping equal projected outcomes and recording the resulting masses as integer pairs.

Since $\psi(2\eps)-2\psi(\eps)=-2\eps\log 2$, the terms with singular derivatives cancel. The linear terms vanish because $\psi'(1/4)-\psi'(1/2)=\log 2$. For $K$ the quadratic terms cancel by symmetry, leaving cubic coefficient $2(16-4)/3=8$. For $J$ the quadratic coefficient is $\psi''(1/4)-\psi''(1/2)=-2$. Hence
\begin{equation}\label{witness}
 K(h^\eps)=8\eps^3+O(\eps^4),\qquad J(h^\eps)=-2\eps^2+O(\eps^3).
\end{equation}
In particular, arbitrarily small \emph{rational} choices of $\eps$ suffice. A second, simpler law supplies the positive vertical direction. Take $A=B$ to be a fair bit and $C,D$ constant. Then $(K,J)=(0,\log 2)$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[wash] (0,-1.83) rectangle (5.45,1.46);
\draw[->,ink] (-1.05,0)--(5.85,0) node[right] {$u$};
\draw[densely dashed,slate] (0,-1.83)--(0,0);
\draw[->,very thick,teal] (0,0)--(0,1.74) node[above] {$v$};
\fill[teal] (0,0) circle (2pt);
\node[teal] at (2.87,.82) {$u>0,\quad v\in\RR$};
\draw[rust,fill=white,thick] (0,-1.04) circle (2.8pt);
\node[anchor=east,text=rust,font=\small] at (-.13,-1.04) {$(0,-1)$};
\foreach \k in {.16,.32,.64,1.28,2.56}{\fill[ink] (\k,-1.04) circle (1.9pt);}
\draw[->,ink] (2.52,-1.37)--(.26,-1.37);
\node[anchor=west,font=\small] at (2.75,-1.04) {$u\to0^+$};
\end{tikzpicture}
\end{center}
\capline{Figure 1}{The desired projection. Scaling the witnesses so that $v=-1$ gives points tending to the missing point. The solid half of the vertical axis belongs to the image. The dashed half is excluded.}

\newpage
\section{A rigid graph with four marks}
The template $H$ has vertex set $\{0,1,\ldots,7\}$ and edge set
\[
 \{02,06,07,13,14,15,16,23,24,27,35,37,46,56\}.
\]
Here $ij$ denotes the unordered pair $\{i,j\}$. We use Hell's graph~\cite{Hell} with the labelling below. Ne\v{s}et\v{r}il~\cite[Figures 3 and 4]{Nes} recounts its history.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,vert/.style={circle,draw=ink,fill=white,inner sep=0pt,minimum size=17pt,font=\small\sffamily\bfseries},marked/.style={vert,draw=teal,fill=wash,text=teal},tag/.style={font=\small\bfseries,text=teal}]
\coordinate (p0) at (0,0);
\coordinate (p2) at (1.8,1.02);
\coordinate (p7) at (1.8,-1.02);
\coordinate (p3) at (3.6,0);
\coordinate (p1) at (5.4,1.02);
\coordinate (p5) at (5.4,-1.02);
\coordinate (p6) at (7.2,0);
\coordinate (p4) at (5.4,2.34);
\draw[ink,line width=.86pt] (p0)--(p2)--(p3)--(p7)--(p0) (p2)--(p7) (p2)--(p4)--(p6)--(p5)--(p3) (p0) .. controls (0,-2.65) and (7.2,-2.65) .. (p6);
\draw[teal,line width=1.35pt] (p3)--(p1)--(p6) (p4)--(p1)--(p5);
\foreach \k in {0,2,7}{\node[vert] at (p\k) {\k};}
\node[vert,fill=ink,text=white] at (p1) {1};
\foreach \k in {3,4,5,6}{\node[marked] at (p\k) {\k};}
\node[tag,above=9pt] at (p3) {$A$};
\node[tag,right=10pt] at (p4) {$B$};
\node[tag,right=10pt] at (p5) {$C$};
\node[tag,right=10pt] at (p6) {$D$};
\node[tag,right=11pt] at (p1) {$o$};
\end{tikzpicture}
\end{center}
\capline{Figure 2}{The centre $o=1$ and its four marked neighbours $(A,B,C,D)=(3,4,5,6)$. Vertex $0$ will serve as the common root of all copies. The colours are only a guide to the construction.}

\begin{lem}\label{rigid}
The identity is the only homomorphism from $H$ to itself.
\end{lem}
\begin{proof}
Call two distinct vertices a pair of \emph{tips} if their common neighbourhood contains an edge. Reading the list above, the pairs and their common neighbourhoods are
\[
 (0,3)\colon\{2,7\},\qquad (3,6)\colon\{1,5\},\qquad (4,5)\colon\{1,6\}.
\]
In particular the tips in each pair are nonadjacent. An endomorphism sends a pair of tips either to a single vertex or to another pair of tips, since the common edge must map to an edge.

The images of $0,3,6$ are distinct. Indeed, $06$ is an edge, and identifying $3$ with either endpoint would make the other pair of tips map to an adjacent pair. The only two tip pairs sharing a vertex meet at $3$. Thus $3$ is fixed and $\{0,6\}$ is preserved. Each of the two common edges $27$ and $15$ maps bijectively onto the corresponding common edge.

If $0,6$ are fixed, the image of $4$ lies in $N(6)=\{0,1,4,5\}$ and must have a neighbour in each of $\{1,5\}$ and $\{2,7\}$, since $4$ is adjacent to $1$ and $2$. Only $4$ qualifies. Its sole neighbours in those pairs are $1$ and $2$, respectively, fixing both of them and then $5$ and $7$.

If $0,6$ are interchanged, the two common edges are interchanged. The image of $4$ must now lie in $N(0)=\{2,6,7\}$ and still meet both pairs. Neither $2$ nor $7$ meets $\{1,5\}$, and $6$ misses $\{2,7\}$. This excludes the interchange.
\end{proof}

\lead{Two roles for the labels}When building the three source graphs, the labels tell us which vertices to identify. When building hosts later, the rigidity just proved will ensure that the image of each vertex belongs to the intended class. The final statements concern ordinary unlabelled graphs.

\newpage
\section{Building the three graphs}\label{building}
\subsection{Encoding two differences by three positive sums}
For a list $w$ of subsets, write $wh=\sum_{S\in w}h_S$, counting repetitions. We need positive sums with differences $K$ and $J$. Expand \eqref{forms} and take the larger of the two negative multiplicities at each subset. Their common negative part in this sense is $w_0$. Adding $K$ and $J$ to it gives $w_1$ and $w_2$, respectively.
\begin{equation}\label{lists}
\begin{array}{c|rrrrrr}
 w_0&ACD&ACD&BCD&AB&C&D\\
 w_1&BCD&AB&AC&AD&CD&CD\\
 w_2&ACD&AC&AD&BC&BD&CD
\end{array}
\qquad
\begin{aligned}
 (w_1-w_0)h&=K(h),\\
 (w_2-w_0)h&=J(h).
\end{aligned}
\end{equation}
All three lists have six entries. In each, the numbers of appearances of $A,B,C,D$ are $(3,2,4,4)$, summing to $13$. The equality of these multiplicities expresses balance in the sense of Chan~\cite{Bal}. It will make density normalization cancel from the comparisons.

\subsection{Five rooted building blocks}
Start with one copy of $H$ as the base, rooted at $0$. An attachment along $S$ identifies the new copy's root and the marks in $S$ with the corresponding base vertices. Every other vertex is fresh. In particular the centre $1$ is fresh. Keep one copy of every repeated edge.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item For $B_j$, attach four copies for \emph{each occurrence} in $w_j$. For instance, $B_0$ has eight copies attached along $ACD$.
\item For $W$, attach one copy per occurrence in the concatenation $w_0,w_1,w_2$.
\item The remaining block is $H$ itself, with no attachments.
\end{itemize}
The $B_j$ have $25$ template copies and $25\cdot7-4\cdot13=123$ nonroot vertices. The corresponding numbers for $W$ are $19$ and $19\cdot7-3\cdot13=94$.

\subsection{Identifying the roots}
In each row of the table take the indicated numbers of disjoint blocks and identify all their roots, making no other identifications. Forget all labels to obtain $F_i$.
\begin{center}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}lrrrrr@{\hspace{19pt}}rr@{}}
\toprule
 & $H$ & $B_0$ & $B_1$ & $B_2$ & $W$ & Vertices & Edges\\ \midrule
 $F_0$ & 10 & 10 & 8 & 9 & 0 & 3392 & 8578\\
 $F_1$ & 1 & 0 & 0 & 0 & 36 & 3392 & 8582\\
 $F_2$ & 10 & 11 & 8 & 8 & 0 & 3392 & 8574\\
\bottomrule
\end{tabular}
\end{center}
All three are connected and contain $685$ copies of $H$. For example, $F_0$ has $1+10\cdot7+27\cdot123$ vertices and $F_1$ has $1+7+36\cdot94$. The block edge counts are $14,310,314,314,238$ in column order. A direct count is included at the end. Section~8 derives the multiplicities from the error estimate.

\newpage
\section{Counting with the root fixed}\label{pin}
We will treat both normalizations at once. For a rooted graph $F$ and $a\in V(G)$ let $N_a(F)$ count maps $F\to G$ sending the root to $a$. Use the same choice of row throughout the argument.
\begin{center}
\renewcommand{\arraystretch}{1.34}
\begin{tabular}{@{}lll@{}}
\toprule
Setting & Pinned value of $F$ at $a$ & Measure $\nu$ on roots\\ \midrule
Numbers & $N_a(F)$ & Counting measure\\
Densities & $N_a(F)/s^{\ord(F)-1}$ & Uniform probability\\
\bottomrule
\end{tabular}
\end{center}
Integrating a pinned value against $\nu$ gives the ordinary count or density. At a fixed $a$, pinned values multiply under identification of roots. Indeed, the choices off the root are independent and the numbers of nonroot vertices add.

Write $h,b_0,b_1,b_2,w$ for the pinned values of the five blocks in table order, and $x_i$ for those of the final graphs. They have common support. Each graph contains a rooted $H$ and maps back to $H$ by its template labels. Work on this support, so $N=N_a(H)\ge1$.

\subsection{A law on the maps of the base}
Let $P$ be uniform on the $N$ pinned maps of $H$. Denote the four marked images by $X_A,X_B,X_C,X_D$. For a tuple $X_S$ write $p_S(y)=P(X_S=y)$. On a random base map put
\[
 g_j=\prod_{S\in w_j}p_S(X_S),\qquad
 a_j=(\E_P g_j^4)^{1/4},\qquad U_j=g_j/a_j .
\]
The number of choices for a copy glued along $S$ is $Np_S(X_S)$, since its root is already pinned. The $24$ attachments of $B_j$ give a factor $N^{24}g_j^4$ for each base map. The $18$ attachments of $W$ give $N^{18}g_0g_1g_2$. Thus the \emph{raw} counts satisfy
\begin{equation}\label{counts}
 N_a(B_j)=N^{25}a_j^4,\qquad N_a(W)=N^{19}\E_P(g_0g_1g_2).
\end{equation}
In particular, $\log(b_0/b_j)=4\log(a_0/a_j)$ in either normalization.

\subsection{The extra factor in H\"older's inequality}
Each $U_j$ has fourth moment one. H\"older applied to $1,U_0,U_1,U_2$ gives $0<Z:=\E_P(U_0U_1U_2)\le1$. The exponents $1+3\cdot25=4\cdot19$ and the orders $7+3\cdot123=4\cdot94$ give
\begin{equation}\label{eta}
 \eta:=\log\frac{h b_0 b_1 b_2}{w^4}=-4\log Z\ge0.
\end{equation}
The expression $-4\log Z$ follows by cancelling the powers of $N$ in \eqref{counts}. The order identity cancels the powers of $s$ for densities. The factor $1$ in H\"older will allow us to compare the new law with the original uniform law.

\newpage
\section{Keeping the two differences under one law}\label{klsection}
At each allowed root the three fourth moments weight base maps differently. To compare them using \eqref{matus} we need a single joint law. The geometric mean of the four laws below will do, with an error controlled by $\eta$.

Write $\KL(Q\Vert P)=\E_Q\log(dQ/dP)$ for relative entropy on a finite space~\cite{KL}. All laws in the following display have the same support. Define
\[
 \frac{dP_j}{dP}=U_j^4,\quad
 \frac{dQ}{dP}=\frac{U_0U_1U_2}{Z},\qquad
 d_*=\KL(Q\Vert P),\quad d_j=\KL(Q\Vert P_j),\quad
 \beta_S=\KL(Q_{X_S}\Vert P_{X_S}).
\]
The normalizations follow from the fourth moments and the definition of $Z$. Let $e$ be the entropy vector of the four marks under $Q$. All these quantities may depend on the root $a$.

\begin{lem}\label{kl}
At each such root,
\begin{align}
 d_*+d_0+d_1+d_2&=\eta,\qquad 0\le\beta_S\le\beta_T\le d_*\quad(S\subseteq T),\label{sum}\\
 \log(b_0/b_j)&=4(w_j-w_0)e+d_0-d_j+4(w_j-w_0)\beta .\label{diff}
\end{align}
\end{lem}
\begin{proof}
Nonnegativity follows from Jensen's inequality. The chain rule writes a divergence as the divergence of any marginal plus the average conditional divergence, proving the comparison for $\beta$. Also
\[
 d_j-d_*=-4\E_Q\log U_j,\qquad
 d_*=\sum_j\E_Q\log U_j-\log Z.
\]
Summation gives the first identity in \eqref{sum}. This is the geometric-mean identity from logarithmic pooling~\cite{Abbas}. For a general connection between integral inequalities and entropy see~\cite{Carlen}. Since $-\E_Q\log p_S(X_S)=e_S+\beta_S$, we obtain
\[
 4(w_j e+\log a_j)=d_j-d_*-4w_j\beta.
\]
Subtract the equation for $j$ from that for $0$ and use $\log(b_0/b_j)=4\log(a_0/a_j)$.
\end{proof}

\subsection{Two one-sided error estimates}
By \eqref{lists} and monotonicity of $\beta$,
\[
 K(\beta)=(\beta_{AC}-\beta_C)+(\beta_{AD}-\beta_D)+2\beta_{CD}-2\beta_{ACD}\ge-2d_*.
\]
After cancelling the common $ACD$, the difference $w_2-w_0$ has five negative entries counted with multiplicity. Hence $J(\beta)\ge-5d_*$. By \eqref{diff} we conclude
\begin{equation}\label{ratios}
 \log(b_0/b_1)\ge4K(e)-8\eta,\qquad
 \log(b_0/b_2)\ge4J(e)-20\eta .
\end{equation}
For example, the first error is bounded below by $-d_1-8d_*\ge-8\eta$. Retaining the sum in \eqref{sum} prevents an extra loss here.

\newpage
\section{From one root to all homomorphisms}
\subsection{Why the block multiplicities work}
The first difference in \eqref{ratios} needs eight copies of $\eta$ to cover its error. Use nine so that a positive copy remains. In the order $(H,B_0,B_1,B_2,W)$ the coefficient vector of $\eta$ is $(1,1,1,1,-4)$. Adding nine times this vector to $(0,1,-1,0,0)$ gives $(9,10,8,9,-36)$. These are the exponents needed for $x_0/x_1$. Put one common copy of $H$ on both sides, and obtain $x_2$ from $x_0$ by replacing one $B_2$ with $B_0$. These are exactly the three rows in Section~\ref{building}. Consequently
\begin{equation}\label{pinnedbounds}
\begin{aligned}
 \kappa&=\log(x_0/x_1)=\log(b_0/b_1)+9\eta\ \ge\ 4K(e)+\eta,\\
 \gamma&=\log(x_2/x_0)=\log(b_0/b_2)\ \ge\ 4J(e)-20\eta.
\end{aligned}
\end{equation}
The common copy gives $x_1=h w^{36}$, which will help control the last term of \eqref{matus}. The two cancellations can also be read off directly from
\[
 \frac{x_0}{x_1}=\frac{b_0}{b_1}\left(\frac{hb_0b_1b_2}{w^4}\right)^9,
 \qquad
 \frac{x_2}{x_0}=\frac{b_0}{b_2}.
\]

\subsection{Averaging with the right weights}
Logarithms do not commute with the sum over roots. Define probability laws $R_i$ on the common support by
\[
 z_i=\log\int x_i\,d\nu,\qquad dR_i=x_i e^{-z_i}\,d\nu .
\]
We henceforth assume that the common support is nonempty. Then $(z_0,z_1,z_2)$ is the host vector. Write $\E_1$ for expectation under $R_1$ and $D_{1i}=\KL(R_1\Vert R_i)$. The normalizing constants appear explicitly in the log likelihood ratios, giving
\[
 D_{1i}=\E_1\log(x_1/x_i)+z_i-z_1.
\]
Put $u=z_0-z_1$ and $v=z_2-z_0$. Substitution for $i=0,2$ yields
\begin{equation}\label{rootids}
 u=D_{10}+\E_1\kappa,\qquad
 v=\E_1\gamma+D_{12}-D_{10}.
\end{equation}
It is important that both expectations use $R_1$, since $K(e)$ and $J(e)$ must be compared at the same root with the same weight.

\begin{lem}\label{avg}
Each host vector in either normalization satisfies
\[
 u\ge D_{10}+4\E_1 K(e)+\E_1\eta\ge0,\qquad
 v\ge4\E_1 J(e)-20u .
\]
\end{lem}
\begin{proof}
The first bound follows from \eqref{pinnedbounds} and \eqref{rootids}. For the second, drop $D_{12}\ge0$ to get $v\ge 4\E_1 J(e)-20\E_1\eta-D_{10}$. Use $\E_1\eta+D_{10}\le u$.
\end{proof}

\newpage
\section{Excluding the negative vertical ray}\label{closure}
The quantity $T(e)=\II_e(C\sep D\mid A)$ in the information inequality has no separate graph in the construction. We bound it by using $z_1$, which is nonnegative for numbers and nonpositive for densities.

\begin{lem}\label{third}
In both settings, $\E_1 T(e)\le u+|z_1|$.
\end{lem}
\begin{proof}
\emph{Numbers.} The law $Q$ at root $a$ lives on $N$ maps, so $T(e)\le\HH_Q(X_A,X_B,X_C,X_D)\le\log N$. On the support, $h=N$ and $w$ is a positive integer. Therefore $e^{z_1}=\sum_a x_1(a)\ge x_1(a)=hw^{36}\ge N$ for every allowed $a$. This proves the bound even with $z_1$ in place of $u+|z_1|$.

\emph{Densities.} Regard $Q$ as a distribution on the images of the seven nonroot vertices. Let $U$ be the product of seven independent uniform laws on $V(G)$. On the set of valid pinned maps, $P/U=s^7/N=1/h$. Consequently
\[
 \KL(Q\Vert U)=\KL(Q\Vert P)-\log h=d_*-\log h .
\]
This divergence dominates $T(e)$. To see this, first project to the three marked images indexed by $A,C,D$. Write $q$ for their joint law, and $U_i$ for the corresponding uniform laws. Factoring $q$ conditionally on $A$ gives
\begin{align*}
 \KL(q\Vert U_A U_C U_D)={}&\KL(q_A\Vert U_A)+T(e)\\
 &+\E_{q_A}\!\left[\KL(q_{C\mid A}\Vert U_C)+\KL(q_{D\mid A}\Vert U_D)\right].
\end{align*}
All extra terms are nonnegative. Now $x_1=hw^{36}\le h$ because $w$ is a pinned density. In this setting $\nu$ is a probability law, so
\[
 -\E_1\log h\le-\E_1\log x_1=-z_1-\KL(R_1\Vert\nu)\le-z_1 .
\]
Finally $\E_1d_*\le\E_1\eta\le u$ by \eqref{sum} and Lemma~\ref{avg}. This completes the proof.
\end{proof}

\subsection{A family of inequalities valid after closure}
Average \eqref{matus} under $R_1$ and use Lemma~\ref{avg}. This gives
\[
 v\ \ge\ -20u-2(\ell+1)\E_1 K(e)-\frac4\ell\E_1 T(e).
\]
Using $4\E_1K(e)\le u$ and Lemma~\ref{third}, we obtain for every integer $\ell\ge1$
\begin{equation}\label{closed}
 \boxed{\quad u\ge0,\qquad
 v+\left(20+\frac{\ell+1}{2}\right)u+\frac4\ell\big(u+|z_1|\big)\ge0.\quad}
\end{equation}
The sign of $z_1$ is fixed within each setting. Thus each displayed inequality is linear on that cone and passes to nonnegative combinations and their limits. At a point of either closed cone with $u=0$, this gives $v\ge-4|z_1|/\ell$ for every $\ell$. Letting $\ell\to\infty$ proves $v\ge0$.

\newpage
\section{Filling the rest of the projection}\label{liftsect}
For the reverse inclusion in \eqref{image}, we need hosts with one possible root image and uniform marginals on the marks. The following construction gives both at once.

\subsection{A table of possible images}
Let $R$ be a nonempty finite relation with columns $A,B,C,D$. In $H$, replace vertex $1$ by a class indexed by the rows of $R$, and each marked vertex by the values occurring in its column. Give $0,2,7$ singleton classes. Keep the classes disjoint with no edges inside them. For each of the four edges from $1$ to a mark, join each row only to its entry in that column. For every other edge use the complete bipartite graph between the corresponding classes. Add no further edges. Denote the result by $G_R$.

Projection to $H$ composed with any map $H\to G_R$ must be the identity by Lemma~\ref{rigid}. Thus the root has just one possible image. The image of $1$ chooses a row, its incident edges force the entries of that row, and all remaining images are forced singletons. Conversely each row works. There are $|R|$ maps of $H$, and the order $s_R$ of the host satisfies $|R|\le s_R\le8|R|$.

Suppose a uniform row projects uniformly onto each of its nonempty subtuples, and put $q_S=\log|\pi_S R|$ and $q_{\rm all}=\log|R|$. The pinned marginal mass is then $e^{-q_S}$ on its support. So $g_j=\exp(-w_j q)$ is constant, $U_j=1$ and $\eta=0$. With one root image the common factor from integrating against $\nu$ cancels in the ratios. Equations \eqref{counts} and \eqref{pinnedbounds} give the exact identities
\begin{equation}\label{hostwitness}
 u=4K(q),\qquad v=4J(q)
\end{equation}
for both normalizations.

\subsection{Type classes and convergence of the full vector}
Take any rational joint law $p$ with entropy vector $e$. For multiples $m$ of its denominator use all length-$m$ words with exactly $mp(y)$ copies of each joint outcome $y$. Splitting each word into four columns gives a relation $R_m$ on four sets of words. This use of the method of types~\cite{Types} is closely related to the projection constructions in~\cite{Chan,CY}.

Each projection is the full marginal type class. Indeed, any two words with those marginal counts differ by a permutation of positions. The same permutation acts bijectively on the joint type class, taking one projection fibre onto the other. Thus all fibres of each projection have the same size. For its marginal law $p_S$, Stirling's formula yields
\[
 q_{m,S}=\log\frac{m!}{\prod_y(mp_S(y))!}=m e_S+O(\log(m+1)).
\]
In particular $q_{m,\rm all}/m\to e_{ABCD}$ and $\log s_{R_m}/m\to e_{ABCD}$. These two limits will give convergence of all three coordinates before projecting.

\newpage
\subsection{The whole lift and the conclusion}
For a relation with uniform projections, the raw log counts at the unique root are $q_{\rm all}$ for $H$, $25q_{\rm all}-4w_jq$ for $B_j$, and $19q_{\rm all}-(w_0+w_1+w_2)q$ for $W$. Multiplying the blocks in the construction therefore gives the three log counts
\[
 685q_{\rm all}-\omega_i q,\qquad
 \begin{array}{l}
 \omega_0=40w_0+32w_1+36w_2,\\
 \omega_1=36w_0+36w_1+36w_2,\\
 \omega_2=44w_0+32w_1+32w_2.
 \end{array}
\]
To obtain log densities, subtract $3392\log s_R$ in each coordinate, including the root in the order. Along the type classes, divide all three coordinates by $m$. We get a point of each closed cone with entries
\[
 z_i=\begin{cases}
 685 e_{ABCD}-\omega_i e &\text{for numbers},\\
 (685-3392)e_{ABCD}-\omega_i e &\text{for densities}.
 \end{cases}
\]
The images are $(4K(e),4J(e))$ by \eqref{hostwitness}. Convergence of these full vectors is what guarantees membership in the images of the cones. Convergence of the two differences alone would not suffice.

\begin{proof}[Completion of the proof of Theorem~\ref{mainT}]
Fix either cone. By \eqref{closed} its image is contained in the right side of \eqref{image}. The lift of the fair-bit law gives $(0,4\log 2)$, so the whole nonnegative vertical ray belongs to the image.

For a prescribed $u>0$ and $v\in\RR$, choose a small positive rational $\eps$ in \eqref{witness} with $K(h^\eps)>0$ and $J(h^\eps)/K(h^\eps)<v/u$. Multiply the lifted point by $u/(4K(h^\eps))$. Its projection is
\[
 \left(u,\ u\frac{J(h^\eps)}{K(h^\eps)}\right).
\]
Add a suitable nonnegative multiple of the lifted fair-bit point to raise the second coordinate to $v$. These operations stay in the cone, proving the reverse inclusion. The nonclosed image and the dimension argument on the first page finish the proof.
\end{proof}

\subsection{Checking the edge counts}
Only edges with both ends identified with the base can be repeated in one attachment. Among the marks the edges are $AC,BD,CD$, and the root is adjacent to $D$. Thus a copy glued along $S$ repeats
\[
 d(S)={\bf1}_{AC\subseteq S}+{\bf1}_{BD\subseteq S}+{\bf1}_{CD\subseteq S}+{\bf1}_{D\in S}
\]
edges. Summing $d(S)$ over the lists $w_0,w_1,w_2$ gives $10,9,9$. Subtracting four times the respective sum from $25\cdot14$ gives $310,314,314$ edges in the $B_j$. For $W$ the count is $19\cdot14-28=238$. Identifying only the roots of blocks preserves the sum of their edge counts, giving the last column in Section~\ref{building}.

\newpage
\section*{Verification and provenance}
The archive gives the edge lists of $F_0,F_1,F_2$, the four auxiliary graphs $B_0,B_1,B_2,W$ and the template $H$. Run \texttt{python3 verify.py} in the extracted directory to reconstruct them and compare the generated graphs with the supplied files. The program uses only the Python standard library.

It checks endomorphisms of $H$, projection of the glued graphs onto $H$, connectivity and all displayed graph sizes. It also compares the integer coefficients in \eqref{lists} and the exponents in \eqref{pinnedbounds}. For the distribution in Section~\ref{info} it computes every marginal probability symbolically as $a/4+b\eps$, keeping the pair $(a,b)$ as integers, and checks the coefficients of each $\psi$-term. No numerical test of a nearly vanishing entropy difference is needed.

For mathematical review, the two main points to check are the transition from pinned to unpinned quantities in \eqref{rootids} and the use of the third coordinate in \eqref{closed}. The finite checks do not certify the proof about limiting cones.

\subsection*{How this draft was prepared}
The graph construction and proposed proof were developed with ChatGPT and recorded in a working draft dated 18 November 2026. At Jonathan Noel's request, ChatGPT prepared this standalone treatment, the argument bounding the conditional mutual information directly in both normalizations, and the verification code on 12 December 2026. Jonathan Noel selected the scope and supplied the information in the historical note. The statement there about understanding a proof applies specifically to the separate manuscript in preparation~\cite{BBN}. This draft is offered for independent mathematical review and exposition.

\begingroup\small\raggedright

\endgroup
\end{document}